\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amsthm,amssymb,booktabs}
\usepackage[left=28mm,right=28mm,top=28mm,bottom=30mm,headheight=15pt,headsep=7mm]{geometry}
\usepackage{xcolor}
\definecolor{ink}{RGB}{22,65,90}
\usepackage[colorlinks=true,allcolors=ink,bookmarksnumbered=true]{hyperref}
\hypersetup{pdftitle={Simple modules do not detect global dimension in Noetherian domains},
 pdfauthor={Riki Kase},pdfsubject={Noncommutative ring theory and homological algebra}}
\numberwithin{equation}{section}
\newtheorem{thm}{Theorem}[section]
\newtheorem{prop}[thm]{Proposition}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}

\newcommand{\F}{\mathbb F}
\newcommand{\Z}{\mathbb Z}

\newcommand{\Om}{\overline{\mathbb F}_2}
\newcommand{\op}{\mathrm{op}}
\newcommand{\sg}{\sigma}
\newcommand{\del}{\delta}
\newcommand{\eps}{\varepsilon}
\DeclareMathOperator{\rgd}{r.gl.dim}
\DeclareMathOperator{\lgd}{l.gl.dim}
\DeclareMathOperator{\pd}{pd}
\DeclareMathOperator{\Ext}{Ext}
\DeclareMathOperator{\Hom}{Hom}

\DeclareMathOperator{\GK}{GKdim}
\DeclareMathOperator{\Kdim}{Kdim}
\DeclareMathOperator{\im}{im}

\makeatletter
\def\ps@paper{\def\@oddhead{\small\textit{Simple modules and global dimension}\hfil Riki Kase\quad\thepage}%
\let\@evenhead\@oddhead\let\@oddfoot\@empty\let\@evenfoot\@empty}
\renewcommand{\maketitle}{\thispagestyle{plain}\begingroup\centering
{\LARGE\bfseries\@title\par}\vspace{10pt}{\large\@author\par}\vspace{9pt}\endgroup}
\makeatother
\title{Simple modules do not detect global dimension\\[2pt] in Noetherian domains}
\author{Riki Kase\\[2pt]\small\href{https://orcid.org/0009-0004-1394-7620}{ORCID 0009-0004-1394-7620}}
\date{}
\begin{document}
\maketitle
\begin{abstract}
We construct a noncommutative domain, Noetherian on both sides,
in which every simple right module has projective dimension two
and a cyclic right module has infinite projective dimension. The
same holds on the left. This answers Test Problems~7 and~8 of
Goodearl and Warfield negatively. The domain is the fixed ring of
an involution on a subring of a two-variable quantum torus over
$\F_2(q)$. The skew group ring gives a second, prime example.
Both rings have left and right Krull dimension two and
Gelfand--Kirillov dimension four over $\F_2$. We also prove that
a Noetherian ring with all maximal right ideals projective is
right hereditary. Thus two is the smallest possible bound on
the projective dimensions of the simple right modules in a
counterexample to Problem~7.
\end{abstract}
\begingroup\small
\par\endgroup

\section{Introduction}\label{sec:intro}

For a ring $R$ write
\[
 s_r(R)=\sup_{S\ \mathrm{simple}}\pd_R S,\qquad
 \rgd R=\sup_{M}\pd_R M ,
\]
where $S$ ranges over simple right $R$-modules and $M$ over all
right $R$-modules. Rings have identity, and Noetherian means
Noetherian on both sides. Modules are right modules unless otherwise
specified. We use Krull dimension in the sense of Rentschler and
Gabriel, writing $\Kdim R_R$ for the dimension of the right regular module.

Goodearl and Warfield pose the following test problems for a
Noetherian ring $R$ \cite[Appendix, pp.~322--323]{GW}.
\begin{itemize}\setlength\itemsep{2pt}
\item[\textup{(7)}] Does $s_r(R)=\rgd R$?
\item[\textup{(8)}] If every simple right $R$-module has finite
projective dimension, does every finitely generated right $R$-module
have finite projective dimension?
\end{itemize}
Problem~7 is also the second question in \cite{MO}. The equality
holds when the global dimension is finite, by Goodearl
\cite[Theorem~16]{Goodearl} and Bhatwadekar
\cite[Proposition~1.1]{Bhat}. Thus Problem~7 asks equivalently
whether a \emph{uniform} finite bound on the projective dimensions
of the simple modules forces finite global dimension \cite[p.~322]{GW}.
In Problem~8 neither the hypothesis nor the conclusion requires
a uniform bound. The conclusion holds for modules of finite length
by induction on length, but a cyclic module can have infinite length.

For background we follow \cite[pp.~322--323]{GW}. Bass
\cite[Proposition~III.6.7(a)]{Bass} gives the equality for rings
module-finite over their Noetherian centres. Stafford
\cite[Lemma~2.1]{Stafford} treated prime Noetherian rings of Krull
dimension one. Warfield \cite[Corollary~14]{Warfield} proved the equality for
fully bounded Noetherian (FBN) algebras over uncountable fields.
Rainwater \cite[Theorem~8 and Corollary~4]{Rainwater} obtained
the result for all FBN rings and for Noetherian rings of Krull
dimension one. For the version with $\Kdim R_R\le1$, apply
Teply \cite[Corollary~2.6]{Teply} to $R^\op$. It is left Noetherian
and right coherent, and its left Krull dimension is $\Kdim R_R$.
Fields \cite[p.~348]{Fields} gave a counterexample under a
one-sided chain condition.

\begin{thm}\label{thm:main}
There is a countable Noetherian domain $A$ of characteristic two
with an automorphism $\sg$ of order two such that
\[
                E=A\rtimes_{\sg} C_2,\qquad H=A^\sg
\]
are noncommutative Noetherian rings. The ring $E$ is prime and $H$
is a domain. For $R=E$ and for $R=H$,
\[
  \pd_R V=2\quad\text{for every simple right module }V,\qquad
  \rgd R=\infty,\qquad \Kdim R_R=2 .
\]
These assertions also hold on the left. The ring $A$ itself has
global dimension two, and all its simple modules on either side have
projective dimension two. The three rings have Gelfand--Kirillov
dimension four over $\F_2$.
\end{thm}

By Rainwater's theorem, neither $E$ nor $H$ is fully bounded.
Teply's result shows that two is the least possible right Krull
dimension for a counterexample to Problem~7.

\begin{cor}\label{cor:tp8}
Write $C_2=\langle g\rangle$ and take $X$ as in
Section~\ref{sec:torus}. Set
\[
 J_E=(1+g)E,\qquad J_H=(1+X)A\cap H .
\]
For each $R\in\{E,H\}$ the cyclic right module $R/J_R$ has infinite
projective dimension. The same holds for the left quotients by
$E(1+g)$ and $A(1+X)\cap H$, respectively. Thus both rings give
negative answers to Test Problem~8.
\end{cor}

\begin{proof}
Proposition~\ref{prop:group} identifies $E/J_E$ with the periodic
module $A_E$ of infinite projective dimension.
Proposition~\ref{prop:period} identifies $J_H$ with a periodic
module of infinite projective dimension. The exact sequence
$0\to J_H\to H\to H/J_H\to0$ gives the assertion for $H/J_H$
by dimension shifting. The anti-automorphism $\iota$ fixes $g$
and sends $1+X$ to $X^{-1}(1+X)$, giving the stated left ideals.
\end{proof}

Two properties make the construction work.
\begin{align}
 &S^\sg\not\simeq S\quad\text{for every simple right }A\text{-module }S,
       \label{eq:move}\\
 &1\notin(1+\sg)A .\label{eq:trace}
\end{align}
Here $S^\sg$ has action $x*a=x\sg(a)$. The first property forces
every simple $E$-module to be induced from $A$. The second gives an
infinite projective dimension by a periodic resolution. To arrange
both properties we keep the trace obstruction in a larger ring and
ensure that every simple $A$-module comes from a reduction in which
two factors are exchanged.

The larger ring is a quantum torus in two variables with the inversion
action. The modular skew group construction and its trace obstruction
are present in Lorenz's version \cite[Example~1.8 of the preprint]{LorenzPre}
of an example of Zalesskii and Neroslavskii \cite{ZN}. The additional issue here is control
of \emph{all} simple modules. We choose infinitely many places of
$\F_2(q)$ and two valuations over each place. A finitely generated
right ideal whose extension to the torus is proper has proper image
under a suitable reduction. Such an ideal cannot be maximal.
This is the point of the specializations in
Sections~\ref{sec:places} and~\ref{sec:capture}.

The proof for $E$ ends in Section~\ref{sec:cross}. Section~\ref{sec:fixed}
obtains the domain $H$ with a different periodic module.
Section~\ref{sec:size} computes dimensions. In particular, every
maximal one-sided ideal in either example has projective dimension
one, by dimension shifting. Section~\ref{sec:threshold} explains why
requiring these ideals to be projective would be too strong.

\section{Two localizations of the quantum torus}\label{sec:torus}

Let $q$ be an indeterminate, $K=\F_2(q)$, and
\[
 B=K\langle X^{\pm1},Y^{\pm1}\mid XY=qYX\rangle .
\]
We use the basis $X^aY^b$ for $(a,b)\in\Z^2$. There is a
$K$-automorphism $\sg$ inverting both generators and a
$K$-linear anti-automorphism $\iota$ inverting $X$ and fixing $Y$.
These assertions follow from the defining relation. The two maps are
involutions and commute. Put $\del=1+\sg$ as an additive operator.
Since $\sg$ pairs opposite exponents and the characteristic is two,
\begin{equation}\label{eq:constant}
                 B^\sg=K\oplus\del B,\qquad 1\notin\del B .
\end{equation}
In particular $\del B$ is the kernel of the constant coefficient
map on $B^\sg$. It is a two-sided ideal of $B^\sg$, since $\del$ is
$B^\sg$-bilinear.

Take $(U,V)=(X,Y)$ or $(Y,X)$. Put $\eps=-1$ in the first case
and $\eps=1$ in the second. Then
\[
 VUV^{-1}=q^\eps U,\qquad
 L_U=K(U)[V^{\pm1};\beta],\qquad \beta(U)=q^\eps U .
\]
We write coefficients to the left of $V$. The nonzero elements of
$K[U^{\pm1}]$ form a left and right Ore set in $B$, since $V$
normalizes this coefficient ring and a finite sum only requires
finitely many denominators. The localization is $L_U$. The
\emph{width} in $V$ of a nonzero Laurent polynomial is the difference
of its highest and lowest $V$-exponents. It is additive under
multiplication. Over a division ring, skew Laurent division shows
that an element of least width in a nonzero one-sided ideal generates
the ideal and that the quotient has dimension equal to this width
over the coefficient division ring. Indeed, shift the lowest exponent
to zero and use the two nonzero end coefficients to reduce all powers
to a consecutive range of the indicated length. No nonzero element
of the ideal can lie in that range.

\begin{lem}\label{lem:torus}
The ring $B$ is a simple Noetherian hereditary domain. A nonzero
element of any right $B$-module has nonzero image in at least one of the two
localizations $L_X,L_Y$. The analogous statement holds on the left.
For $0\ne f\in B$ the module $B/fB$ has finite length.
\end{lem}

\begin{proof}
The first assertion is the rank-two case of the quantum torus
result of McConnell and Pettit \cite{MP}, recalled in
\cite[p.~323]{Gupta}. We include the argument. The skew Laurent
presentation over $K[U^{\pm1}]$ gives a Noetherian domain. In a
nonzero two-sided ideal choose an element with the least number of
terms and normalize its constant term to one by a monomial unit.
Subtracting its conjugates by $X$ and $Y$ shows that both conjugates
equal it. Infinite order of $q$ leaves only the constant term.

Suppose $0\ne v$ has zero image in both localizations. Then $v$ satisfies
nonzero Laurent relations in $X$ alone and in $Y$ alone. Thus each of
$vK[X^{\pm1}]$ and $vK[Y^{\pm1}]$ has finite dimension. Reduce
the $X$-powers in $vX^aY^b$, commute them past $Y^b$, and then
reduce the $Y$-powers. This makes $vB$ finite dimensional, say of
dimension $d>0$. Taking determinants of the commutation relation on
$vB$ gives $q^d=1$, a contradiction. The same argument works on
the left. Exactness of localization now bounds the length of a
chain in $B/fB$ by the sum of the two widths of $f$. Each strict
step is detected in at least one localization.

For completeness, $B$ has right global dimension at most two.
If $T_U=K[U^{\pm1}]$ and $M$ is a right $B$-module, there is an
exact sequence
\[
 0\longrightarrow M^\beta\otimes_{T_U} B
 \longrightarrow M\otimes_{T_U} B\longrightarrow M\longrightarrow0
\]
with first map $m\otimes b\mapsto m\otimes Vb-mV\otimes b$ and
last map multiplication. Here $m*r=m\beta(r)$. The highest power
of $V$ proves injectivity, and the relations in the cokernel move
every power of $V$ to the first factor. The induced modules have
projective dimension at most one because $T_U$ is hereditary and
$B$ is free as a left $T_U$-module.

For finitely generated $M$, take a length-two resolution by finitely
generated projectives. Localizing its dual on the left at either
coefficient ring computes the dual complex of the localized
resolution, as is seen first on finite free modules and then on
summands. Thus $\Ext^2_B(M,B)$ vanishes at both localizations,
since the $L_U$ are hereditary. Left detection gives
$\Ext^2_B(M,B)=0$. The last map of the dual complex is therefore a
split epimorphism. Finite projective biduality splits the first
inclusion of the resolution. In particular, all right ideals of $B$
are projective. The anti-automorphism gives the other side.
\end{proof}

\section{Pairs of valuations}\label{sec:places}

For each integer $i\ge2$ put $Q=2^i$, $n=Q-1$, and choose a
generator $\zeta=\zeta_i$ of $\F_Q^\times$ in $\Om$. Let $\pi_i$
be its monic minimal polynomial over $\F_2$, evaluated at $q$.
Its degree is $i$, so the $\pi_i$ are pairwise distinct. Use
$(U,V)=(X,Y)$ for even $i$ and $(U,V)=(Y,X)$ for odd $i$.
The notation $Q,n,\zeta,U,V,\eps$ in this section depends on $i$.

\subsection{The specializations}
In $\Om((t))$ let $\tau$ raise each coefficient to the $Q$th
power and fix $t$. Identify $q$ with $\zeta+t$. We require a unit
series $z=\sum_{j\ge0}z_jt^j$ with
\begin{equation}\label{eq:frob}
             \tau z=qz,\qquad z_0^n=\zeta .
\end{equation}
Choose $z_0$ first. The remaining coefficients can be chosen
recursively in $\Om$ by
\[
                 z_j^Q-\zeta z_j=z_{j-1}\qquad(j\ge1).
\]
The map $\tau$ fixes $K$, and $\tau^m z=q^m z$ gives infinitely
many distinct conjugates. Consequently $z$ is transcendental over
$K$. For $s=+1,-1$ we obtain embeddings
\[
  \lambda_i^s:K(U)\hookrightarrow\Om((t)),\qquad
       q\longmapsto\zeta+t,\quad U\longmapsto z^s.
\]
Let $v_i^s$ be the induced $t$-adic valuation. The automorphism
$\beta$ corresponds to $\tau^{s\eps}$ and hence preserves $v_i^s$.
Extend the valuation to $L_U$ by
\begin{equation}\label{eq:gauss}
 \nu_i^s\Big(\sum_j c_j V^j\Big)=\min_{c_j\ne0} v_i^s(c_j),
             \qquad \nu_i^s(0)=+\infty .
\end{equation}
For nonzero $x,y\in L_U$ one has
$\nu_i^s(xy)=\nu_i^s(x)+\nu_i^s(y)$. Indeed $\pi_i$ has
value one because $\zeta$ is a simple root. After removing central
powers of $\pi_i$, two elements of value zero reduce to nonzero
elements of a skew Laurent domain over the residue field. Their
product still has value zero. Restrict these valuations to $B$.
Since $B$ is an Ore domain, each extends uniquely to its division
ring of fractions by
$\nu_i^s(ab^{-1})=\nu_i^s(a)-\nu_i^s(b)$ for $b\ne0$.
Taking a common right denominator verifies independence of the
representative and the valuation inequality. The Ore relation for
moving a numerator past a denominator gives multiplicativity.

\begin{lem}\label{lem:sparse}
The valuations satisfy $\nu_i^s(\pi_j)=1$ if $i=j$ and zero
otherwise. Each nonzero element of $B$ has value zero for all but
finitely many pairs $(i,s)$. More precisely, for a fixed choice of
$U$ and any finite list of nonzero elements of $K(U)$, all their
values are zero at both signs for all sufficiently large $i$ of
the chosen parity.
\end{lem}

\begin{proof}
The first assertion follows since the $\pi_j$ are separable and
pairwise distinct.
The orbit of $z_0^s$ under $Q$-power Frobenius consists of the
elements $\zeta^{sm}z_0^s$, and so has length $n$. Thus $z_0^s$
has degree $n$ over $\F_Q$. For any nonzero $f\in\F_2[q,U]$ take
$i>\deg_q f$ and $n>\deg_U f$. The polynomial $f(\zeta,U)$ is
nonzero and cannot vanish at $z_0^s$. This proves the assertion
for polynomials and then for fractions. Apply it to the coefficients
of the two Laurent presentations of an element of $B$.
\end{proof}

\subsection{The subring and its reductions}
Define
\begin{equation}\label{eq:A}
 A=\{b\in B:\nu_i^s(b)\ge0\text{ for all }i,s\},\qquad
 D=\langle\pi_i:i\ge2\rangle_{\rm mult}.
\end{equation}
The set $D$ consists of central elements and includes one.
Lemma~\ref{lem:sparse} gives $D^{-1}A=B$. In particular $A$ is
a countable domain containing $X^{\pm1},Y^{\pm1},q^{\pm1}$.
The automorphism $\sg$ exchanges the two valuations over each $i$.
The anti-automorphism $\iota$ exchanges them when $U=X$ and
preserves them when $U=Y$. In fact, rewriting coefficients on the
left after reversing a product only applies a power of $\beta$.
Thus both maps restrict to $A$.

\begin{prop}\label{prop:fibres}
For each $i$ there are fields $k_i^s\subseteq\Om$ and automorphisms
$\beta_i^s$ such that reduction induces
\begin{equation}\label{eq:product}
 A/\pi_i A \ \simeq\ L_i^+\times L_i^-,
       \qquad L_i^s=k_i^s[V^{\pm1};\beta_i^s].
\end{equation}
The involution $\sg$ exchanges the factors. Each factor is a
Noetherian hereditary domain, is not a division ring, and has
finite-length quotients by nonzero one-sided ideals.
\end{prop}

\begin{proof}
Set $C_U=A\cap K[U^{\pm1}]$ for this choice of $U$. Let $k_i^s$
be the image of $C_U$ under reduction at $\lambda_i^s$. Any unital
subring of $\Om$ is a field, since each of its nonzero elements
has finite multiplicative order. Conjugation by $V$ preserves $C_U$
and induces $\beta_i^s$. If $b=\sum c_jV^j\in A$, all $c_j$ have
nonnegative values at \emph{both} signs over $i$. Multiplying
them by a common product of $\pi_l$ with $l\ne i$ puts them in
$C_U$, by Lemma~\ref{lem:sparse}. The multiplier has nonzero image
in $k_i^s$. Hence all the residues of the $c_j$ belong to $k_i^s$.
Coefficientwise reduction gives a homomorphism onto each factor
since its image contains $k_i^s$ and $V^{\pm1}$.

To separate the two factors use
\begin{equation}\label{eq:e}
               e_i=\frac{U^n+q^{-1}}{q+q^{-1}} .
\end{equation}
The denominator is a unit of $A$, since each $\zeta_l$ has order
at least three. Thus $e_i\in A$, and its reductions are $(1,0)$
by \eqref{eq:frob}. This proves simultaneous surjectivity.
The common kernel consists of elements positive at both signs.
Division by $\pi_i$ gives exactly $\pi_i A$ as the kernel.
The remaining assertions follow from the action on valuations
and the width calculation in Section~\ref{sec:torus}.
\end{proof}

Write $\rho_i^s:A\to L_i^s$ for the component maps and
$P_i^s=\ker\rho_i^s$. In particular $\sg(e_i)$ reduces to $(0,1)$.
We will only need that the two factors in \eqref{eq:product}
are skew Laurent rings over fields. No description of the entire
residue fields is required.

\section{Maximal right ideals and projective dimension over the base}\label{sec:capture}

\begin{lem}\label{lem:patch}
The ring $A$ is Noetherian and has right global dimension at most two.
\end{lem}

\begin{proof}
Fix a nonzero right ideal $J$ of $A$. The right ideal $JB$ is
finitely generated projective over $B$, by Lemma~\ref{lem:torus}.
Choose generators $a_1,\dots,a_m$ from $J$ and a splitting of the
resulting epimorphism $B^m\to JB$. Write $c_j:JB\to B$ for its
coordinates, so
\begin{equation}\label{eq:coords}
                x=\sum_j a_j c_j(x)\qquad(x\in JB).
\end{equation}
In the division ring of fractions of $B$, each $c_j$ is left
multiplication by a fixed element $d_j$. Indeed, tensor the splitting
with the division ring, where the nonzero ideal becomes the regular
module. All $d_j\ne0$ have only finitely many nonzero values, by
writing them as fractions and applying Lemma~\ref{lem:sparse}.
Choose $d\in D$ so that every $dd_j$ has nonnegative values everywhere.
For $x\in J$, $dc_j(x)$ belongs to $B$ and has nonnegative values,
so it lies in $A$.

Put $J_0=\sum a_j A$. The map
\[
 J\longrightarrow (A/dA)^m,\qquad
             x\longmapsto (dc_j(x)+dA)_j
\]
has kernel contained in $J_0$ by cancellation and \eqref{eq:coords}.
A factorization of $d$ into the central $\pi_i$ gives a finite
filtration of $A/dA$ with successive factors $A/\pi_i A$, including
repetitions. These factors are Noetherian by
Proposition~\ref{prop:fibres}. The image is therefore Noetherian
and surjects onto $J/J_0$. Thus $J$ is finitely generated.
The map $\iota$ gives left Noetherianity.

For the homological bound, let $G:A^m\to JB$ be given by
$G(y)=\sum a_j d^{-1}y_j$. The map $x\mapsto (dc_j(x))_j$
exhibits $J$ as a summand of $W=G^{-1}(J)$, with retraction $G|_W$.
We have $dA^m\subseteq W$. Each module over $A/\pi_i A$ has
projective dimension at most two over $A$. Indeed the quotient ring
is right hereditary and has projective dimension at most one over
$A$, by regularity of $\pi_i$. A length-one projective resolution
over the quotient gives the assertion. Filtering $A^m/W$ by the
successive factors of $d$ now gives $\pd_A(A^m/W)\le2$. Hence
$\pd_A J\le\pd_A W\le1$ for nonzero $J$. The criterion for global
dimension using cyclic modules gives $\rgd A\le2$.
\end{proof}

\begin{prop}\label{prop:capture}
Every maximal right ideal $J$ of $A$ contains some $\pi_i$.
In particular each simple right $A$-module $S$ is supported on
one factor in \eqref{eq:product}. Some $a\in A$ acts on $S$ as the
identity while $\sg(a)$ acts as zero.
\end{prop}

\begin{proof}
Suppose $JB\ne B$. Apply Lemma~\ref{lem:torus} to the element $1+JB$ of the
right $B$-module $B/JB$ and
choose $U$ with $JL_U\ne L_U$. The ideal $J$ is nonzero,
since $A$ has a nonzero proper ideal $\pi_i A$. Pick a nonzero
$f\in J$ of least $V$-width. Every nonzero element of $JL_U$ can
be multiplied on the right by a nonzero element of $K[U^{\pm1}]$
and then by an element of $D$ to put it in $J$, without changing
its width. Thus $JL_U=fL_U$ and $f$ has positive width.

Choose a finite generating set $a_1,\ldots,a_m$ of $J$ over $A$.
Clearing right coefficient denominators in $a_j\in fL_U$ and then
clearing central denominators gives
\begin{equation}\label{eq:clearwidth}
 a_j s_j=f b_j,\qquad
  0\ne s_j\in A\cap K[U^{\pm1}],\quad b_j\in A .
\end{equation}
Take $i$ of the parity corresponding to this $U$, sufficiently
large that each $s_j$ and both end coefficients of $f$ have
value zero at the positive sign. This is possible by
Lemma~\ref{lem:sparse}. In $L_i^+$ the images of the $s_j$
are units, and $\rho_i^+(f)$ still has positive width. Thus
\eqref{eq:clearwidth} gives
\[
       \rho_i^+(J)\subseteq\rho_i^+(f)L_i^+\ne L_i^+ .
\]
The proper right ideal $J+P_i^+$ must equal $J$ by maximality.
In particular $\pi_i\in J$, contrary to $JB\ne B$.

It follows that $JB=B$. Clearing central denominators in an
expression for one gives $J\cap D\ne\varnothing$. Each $\pi_i$
acts on $A/J$ by an endomorphism, either zero or invertible.
Some factor of an element of $J\cap D$ must act as zero. The
last assertions follow from \eqref{eq:product} by using $e_i$ or
$\sg(e_i)$. In particular \eqref{eq:move} holds.
\end{proof}

\begin{cor}\label{cor:two}
Every simple right $A$-module has projective dimension two.
In particular $\rgd A=\lgd A=2$.
\end{cor}

\begin{proof}
Let $S=A/J$ be simple and choose $\pi=\pi_i$ with $S\pi=0$.
If $J$ were projective, then $J/J\pi$ would be projective over
$A/\pi A$. It contains the nonzero simple submodule
$\pi A/J\pi\simeq S$, by centrality and regularity. But neither
skew Laurent factor has a simple right ideal. Indeed a nonzero
principal right ideal is isomorphic to the regular module of a
domain that is not a division ring. Thus the product ring, its
free modules and their summands have zero socle. This contradiction
gives the lower bound. Apply Lemma~\ref{lem:patch} and $\iota$.
\end{proof}

\section{The skew group ring}\label{sec:cross}

Let $E=A\rtimes_{\sg} C_2$, with $g^2=1$ and $ga=\sg(a)g$.
This ring is free of rank two over $A$ on each side, hence
Noetherian. The anti-automorphism $\iota$ extends by fixing $g$.

\begin{prop}\label{prop:group}
The ring $E$ is prime. Every simple right $E$-module has projective
dimension two, and $\rgd E=\infty$.
\end{prop}

\begin{proof}
Let $W$ be simple over $E$. It is finitely generated over $A$.
Take a maximal $A$-submodule $T$ of $W$. The intersection
$T\cap Tg$ is $E$-stable and proper, hence zero. Thus $W_A$
embeds into the sum of the two simple $A$-modules $W/T$ and
$W/Tg$. Take a simple $A$-submodule $S\subset W$. Then
$Sg\simeq S^\sg\not\simeq S$ by Proposition~\ref{prop:capture}.
We get $W=S\oplus Sg$ as $A$-modules, since the sum is $E$-stable.
Multiplication identifies $S\otimes_A E$ with $W$. Induction
is exact and preserves projectives, so $\pd_E W\le2$. Restriction
also preserves projectives and $S$ is a summand, giving equality.

Give $A$ the right $E$-action $xg=\sg(x)$ extending its regular
right action. Put $w=1+g$. There is an exact sequence
\begin{equation}\label{eq:periodic}
 0\longrightarrow A\xrightarrow{x\mapsto wx}
 E\xrightarrow{a+gb\mapsto a+b} A\longrightarrow0 .
\end{equation}
Indeed $wg=w$ and in characteristic two the kernel consists of
the elements $wa$. Since $wE=wA$, this identifies $A_E$ with
$E/wE$. A section would take one to an element fixed by
right multiplication by $g$, necessarily $a+g\sg(a)$, with
$a+\sg(a)=1$. This contradicts \eqref{eq:constant}. Hence $A_E$
is nonprojective and is its own first syzygy. It follows that
$\pd_E A=\infty$.

To prove primeness, localize at $D$ to obtain
$F=B\rtimes_\sg C_2$. A nonzero two-sided ideal of $F$ disjoint
from $B$ projects injectively onto a nonzero two-sided ideal of $B$
under $a+bg\mapsto a$. Indeed a nonzero element $bg$ in the kernel
would give $b$ on multiplication by $g$. Since $B$ is simple the
ideal contains $1+ug$ with $u\ne0$. Commutators with $b\in B$
have zero projection, whence $bu=u\sg(b)$. For $b=X$ this is
impossible, since the least $X$-exponents on the two sides differ
by two. Thus $F$ is simple. Each nonzero two-sided ideal of $E$
therefore contains an element of $D$, by clearing central
denominators. The product of two such ideals is nonzero.
\end{proof}

The anti-automorphism gives the left-hand assertions as well.
The element $w$ has square zero, so obtaining a domain requires
a further step.

\section{The fixed domain}\label{sec:fixed}

Set $H=A^\sg$ and $I=\del A$. The ideal $I$ of $H$ is proper
by \eqref{eq:constant}. We first record two consequences of the
specializations.
\begin{equation}\label{eq:fixedred}
            H/I\simeq K,\qquad H/\pi_i H\simeq L_i^+ .
\end{equation}
Indeed, $1+\del(e_i)\in\pi_i A$ by \eqref{eq:e}, and
$r_i=(1+\del(e_i))/\pi_i$ belongs to $H$. Thus $\pi_i$ is already
invertible in $H/I$. Since $D$ consists of central fixed regular
elements, $D^{-1}H=B^\sg$ and $D^{-1}I=\del B$. Localizing $H/I$
and using \eqref{eq:constant} gives the first isomorphism. For the
second, lift $(x,0)$ in \eqref{eq:product} and apply $\del$.
The restriction of $\rho_i^+$ to $H$ is therefore onto. Its kernel
is $H\cap\pi_i A=\pi_i H$, since the factors are exchanged and
$\pi_i$ is regular. In particular $H$ is noncommutative, since the
image of $U$ in $L_i^+$ is nonzero and conjugation by $V$ multiplies
it by $\zeta_i^\eps\ne1$. As a subring of $A$, the ring $H$ is a domain.

\subsection{Restriction of scalars}

\begin{lem}\label{lem:dual}
There are finitely many pairs $a_j,b_j\in A$ with
\begin{equation}\label{eq:separation}
          \sum_j a_j b_j=1,\qquad \sum_j a_j\sg(b_j)=0 .
\end{equation}
The ring $A$ is finitely generated projective over $H$ on each
side. For every right $A$-module $M$,
\begin{equation}\label{eq:pd}
                    \pd_H M_H=\pd_A M .
\end{equation}
\end{lem}

\begin{proof}
The left ideal generated by $c-\sg(c)$ for $c\in A$ is all of $A$.
Otherwise a maximal left ideal containing these differences gives
a simple left quotient in which all the differences kill the class
of one. This contradicts the left-hand version of
Proposition~\ref{prop:capture}, obtained by $\iota$.
Write $1=\sum u_l(c_l-\sg(c_l))$. For each $l$ take the two
pairs $(u_lc_l,1)$ and $(-u_l,\sg(c_l))$ to obtain
\eqref{eq:separation}. Expanding and applying $\sg$ gives
\begin{equation}\label{eq:dual}
 x=\sum_j a_j\del(b_j x)=\sum_j\del(xa_j)b_j\qquad(x\in A).
\end{equation}
These are finite dual bases on both sides.

For an $H$-linear map $f$ between right $A$-modules set
\[
                   \overline f(x)=\sum_j f(xa_j)b_j .
\]
It is $A$-linear. Indeed expand $c a_j$ in the first dual basis of
\eqref{eq:dual} and use the second to obtain
\[
 \overline f(xc)=
 \sum_{l,j}f(xa_l)\del(b_lca_j)b_j
 =\sum_l f(xa_l)b_lc .
\]
An $A$-linear map is unchanged. In particular a section over $H$
of an $A$-linear epimorphism gives an $A$-linear section. Thus
a right $A$-module is projective precisely when its restriction
is projective, the forward implication following from projectivity
of $A_H$. Applying this to the syzygies in a free $A$-resolution
proves \eqref{eq:pd}.
\end{proof}

\subsection{Noetherianity}

\begin{lem}\label{lem:fixednoeth}
The rings $B^\sg$ and $H$ are Noetherian.
\end{lem}

\begin{proof}
Use $T_X=K[X^{\pm1}]$ and $B=T_X[Y^{\pm1};\beta]$.
For a right ideal $J$ of $B^\sg$ and $n\ge0$, let $C_n$ consist
of the coefficients of $Y^n$ in the elements of $J$ supported in
$Y$-degrees $[-n,n]$. These are additive groups. Multiplication on
the right by
\[
                       rY^m+\sg(r)Y^{-m},\quad m>0,\quad r\in T_X
\]
takes $c\in C_n$ to $c\beta^n(r)\in C_{n+m}$. In particular the
$C_n$ increase, and their union is a right ideal of $T_X$. Choose
finitely many elements of $J$ whose top coefficients generate that
union, with degrees at most $N$. For any element of $J$ of top
degree greater than $N$, the displayed multipliers let us subtract
a combination of the chosen elements to cancel the top coefficient.
Invariance cancels the bottom coefficient as well.

The remaining part of $J$, in degrees $[-N,N]$, is a submodule
over the polynomial ring $K[X+X^{-1}]$. It is finitely generated
since the whole bounded part of $B$ is a finite right module over
that ring. To see this, write coefficients on the right of $Y^j$
and use that $T_X$ is generated by $1,X$ over $K[X+X^{-1}]$.
This proves right Noetherianity of $B^\sg$.

For a right ideal $J$ of $H$, the ideal $JA$ is finitely generated
over $A$, hence over $H$ by Lemma~\ref{lem:dual}. Its image
$\del(JA)=JI$ is consequently finitely generated. The module $J/JI$
over $H/I=K$ is unchanged by localization at $D$. It is therefore
a quotient of the right ideal $D^{-1}J$ of $B^\sg$ and is finitely
generated over $B^\sg$. This action factors through
$B^\sg/\del B=K$, so $J/JI$ is finite dimensional over $K$.
Hence $J$ is finitely generated. The map $\iota$ preserves both
fixed rings and gives the left-hand assertions.
\end{proof}

\subsection{The simple modules}

\begin{prop}\label{prop:fixedtwo}
Every simple right $H$-module has projective dimension two.
\end{prop}

\begin{proof}
Write the module as $H/J$. If $I\subseteq J$, then $J=I$ by
\eqref{eq:fixedred}. There is an exact sequence
\[
               0\longrightarrow H\longrightarrow A
                  \xrightarrow{\del} I\longrightarrow0 .
\]
It does not split. A right $H$-linear retraction $f:A\to H$ would
give $1=f(1)=\sum_j f(a_j)\del(b_j)\in I$ by \eqref{eq:dual}.
Since $A_H$ is projective, $\pd_H I=1$ and $\pd_H(H/I)=2$.

If $I\not\subseteq J$, then $JA\ne A$ since $\del(JA)=JI\subseteq J$.
Take a maximal right ideal $\mathfrak m$ of $A$ containing $JA$. The simple
module $S=A/\mathfrak m$ stays simple on restriction. Indeed, choose $a$ as
in Proposition~\ref{prop:capture}. For every $b\in A$, the element
$\del(ab)\in H$ acts on $S$ exactly as $b$ does.
The nonzero map $H/J\to S_H$ induced by inclusion is therefore
an isomorphism. Apply \eqref{eq:pd} and Corollary~\ref{cor:two}.
\end{proof}

\subsection{A periodic module over the domain}

The trace map $\del\colon A\to H$ has nonzero cokernel $H/I\simeq K$.
We change the involution on the module to remove this cokernel
while retaining an obstruction to splitting.

\begin{prop}\label{prop:period}
On $A_H$ define $\theta(x)=X^{-1}\sg(x)$ and $N=1+\theta$.
Then $\Omega=\ker N=\im N$ is a nonzero finitely generated right
$H$-module of infinite projective dimension. Left multiplication
by $1+X$ gives an isomorphism of right $H$-modules
\[
                \Omega\xrightarrow{\ \sim\ }(1+X)A\cap H .
\]
\end{prop}

\begin{proof}
The map $\theta$ is $H$-linear and $\theta^2=1$, so $N^2=0$.
If $\theta(x)=x$, then $x\del(a)=N(xa)$ for $a\in A$. Thus
$\ker N/\im N$ is killed by $I$ and is unchanged on localization
at $D$. On $B$ the involution exchanges the monomials of degrees
$(r,s)$ and $(-1-r,-s)$. There is no fixed degree. Taking one
term from each pair in a fixed vector gives a preimage under $N$.
By exactness of localization this proves $\ker N=\im N$ on $A$.
Since $N(1)=1+X^{-1}\ne0$, we have $\Omega\ne0$ and
\begin{equation}\label{eq:periodH}
             0\longrightarrow \Omega\longrightarrow A
                \xrightarrow{N}\Omega\longrightarrow0
\end{equation}
is exact. Its middle term is finitely generated projective.

If $\Omega$ were projective, we could choose a section
$s:\Omega\to A$ of $N$ in \eqref{eq:periodH}. Then $r=1-sN$
maps $A$ into $\Omega$ and restricts to the identity on $\Omega$.
Thus $G=sr$ is an $H$-linear endomorphism of $A$ with $NG(x)=x$
for $x\in\Omega$. By \eqref{eq:dual},
\[
 G(x)=\sum_j G(a_j)\del(b_j x)=c x+d\sg(x)\qquad(c,d\in A).
\]
For $x\in \Omega$ we have $\sg(x)=Xx$, so $G(x)=b x$ with $b=c+dX$.
Cancelling a nonzero $x\in \Omega$ on the right gives
\[
                      1=b+X^{-1}\sg(b)X .
\]
This is impossible in $B$ by taking the coefficient of the identity
monomial. Conjugation by $X$ preserves every degree and acts
trivially on constants. Consequently $\Omega$ is nonprojective, and
\eqref{eq:periodH} gives $\pd_H \Omega=\infty$ by dimension shifting.

Finally, left multiplication by $1+X$ is right $H$-linear and
injective since $A$ is a domain. For each $x\in A$,
\[
   \sg\bigl((1+X)x\bigr)=(1+X^{-1})\sg(x)=(1+X)\theta(x).
\]
Cancelling $1+X$ shows that $(1+X)x\in H$ exactly when
$\theta(x)=x$, or equivalently $x\in\Omega$. This proves the
asserted isomorphism.
\end{proof}

The anti-automorphism $\iota$ restricts to $H$ and gives
the corresponding left-hand conclusions.

\section{Krull dimension and growth}\label{sec:size}

\subsection{Krull dimension on both sides}
For a Noetherian module, dimension at most zero means finite
length, including the zero module in this convention. Dimension
at most $d+1$ means that in every descending chain the successive
factors eventually have dimension at most $d$. For these finite
bounds the property is inherited by subquotients and preserved by
extensions. For the latter, intersect a descending chain with the
submodule and project it to the quotient. Each successive factor
is an extension of the corresponding two factors, so induction
on the bound applies.

\begin{prop}\label{prop:krull}
For $R=A,E,H$ we have $\Kdim R_R=\Kdim {}_R R=2$.
\end{prop}

\begin{proof}
First consider a chain
\[
             A\supseteq J_0\supseteq J_1\supseteq\cdots
                 \supseteq fA,\qquad 0\ne f\in A .
\]
The extensions $J_lB$ stabilize by Lemma~\ref{lem:torus}.
So do all the integers
\[
     m_i^s(J_l)=\min_{0\ne x\in J_l}\nu_i^s(x)
\]
simultaneously. Indeed they are nondecreasing, bounded by
$\nu_i^s(f)$, and only finitely many of those bounds are nonzero.

For a successive factor $M=J_l/J_{l+1}$ after stabilization,
$D^{-1}M=0$. Since $M$ is finitely generated, a single element of
$D$ kills it. We claim that for every $(i,s)$ each element of $M$
is annihilated by some element outside $P_i^s$.
Given $0\ne x\in J_l$, take $0\ne y\in J_{l+1}$ with
$\nu_i^s(y)\le\nu_i^s(x)$. In the division ring of fractions write
$y^{-1}x=ab^{-1}$ with $a,b\in A$, clearing central denominators
if needed. Thus $xb=ya$ and $\nu_i^s(a)\ge\nu_i^s(b)=m\ge0$.
Take $e=e_i$ or $\sg(e_i)$ with residue one at $s$ and zero at
the opposite sign. Then
\[
       a'=ae^m/\pi_i^m,\qquad b'=be^m/\pi_i^m
\]
belong to $A$. At the other sign the power of $e$ compensates for
the denominator, and the values at all other places remain nonnegative.
Now $xb'=ya'$ and $\nu_i^s(b')=0$, proving the claim.

This annihilator property passes to every subquotient of $M$.
Filter $M$ using the central factors of its annihilator in $D$
and split each layer according to \eqref{eq:product}. Each
resulting factor is a finitely generated torsion module over
some $L_i^s$. It has finite length since each of its generators
generates a quotient by a nonzero right ideal. Hence $M$ has
finite length. We have proved $\Kdim(A/fA)\le1$. In any descending
chain of right ideals of $A$, each successive quotient with
nonzero lower ideal is a subquotient of such a module. Thus
$\Kdim A_A\le2$. The same bound holds for $E_E$ by restriction
to the finite free module $E_A$.

For $J\subseteq J'$ right ideals of $H$, suppose $J'A/JA$ has finite
length over $A$. It has finite length over $H$ as well, by the
restriction argument in Proposition~\ref{prop:fixedtwo}. Its image
$J'I/JI$ under $\del$ has finite length. So does $J'/J'I$ by
\eqref{eq:fixedred} and Noetherianity. It follows that $J'/J$
has finite length. Applying this implication to successive factors
of chains in $[J,J']$ shows that $\Kdim(J'A/JA)\le1$ implies
$\Kdim(J'/J)\le1$. Applying the latter implication to chains in
$H$ proves $\Kdim H_H\le2$.

For the lower bound, fix $i$ and use the chain of powers of $\pi_i$
in each ring $R$. The successive quotients are isomorphic to
$R/\pi_i R$. For $A$ and $H$ these are non-Artinian by
\eqref{eq:product} and \eqref{eq:fixedred}, since a skew Laurent
domain over a field is not a division ring. For $E$ the quotient
is $M_2(L_i^+)$. Indeed identify the second factor with the first
via $\sg$, put the two factors on the diagonal and send $g$ to
the exchange matrix. This is non-Artinian as well. The
anti-automorphism gives the bounds on the left.
\end{proof}

\subsection{Growth over the prime field}
We use Gelfand--Kirillov dimension over $\F_2$, taking the supremum
of the growth exponents of finite dimensional subspaces containing
one. For any such subspace $W$ of $A$, write a basis in the
monomials $X^aY^b$ with a common polynomial denominator $d(q)$.
Choose $c\ge1$ bounding the absolute values of the exponents
and the numerator degrees. In a product of $m$ monomials with
exponents $(a_j,b_j)$ the resulting exponents have absolute value
at most $cm$. The extra power of $q$ is exactly
\[
        q^{-\sum_{j<l} b_j a_l},
        \qquad \left|\sum_{j<l}b_j a_l\right|\le c^2\binom m2 .
\]
A common denominator $q^{c^2m^2}d(q)^m$ therefore leaves numerator
degrees $O(m^2)$ for $O(m^2)$ monomials. Hence $\dim W^m=O(m^4)$.

Conversely take the span of $1,q,X^{\pm1},Y^{\pm1}$. For
$0\le a,b<m$ one has
\[
                q^{am+b}=X^aY^mX^{-a}Y^{-m}q^b .
\]
Thus $W^{7m}$ contains the $m^4$ independent elements
$q^j X^rY^s$ with $0\le j<m^2$ and $0\le r,s<m$.
This proves $\GK A=4$. The inclusions $H\subset A\subset E$
give one direction of comparison. In the other direction each
larger ring is finitely generated projective over the smaller on
the right, so its left regular action embeds it into a matrix ring
over the smaller ring by extending maps by zero on a complement.
Taking the span of matrix entries bounds the growth exponent
by that of the smaller ring. Hence $\GK H=\GK E=4$.

None of these algebras is finitely generated over $\F_2$.
Indeed, by \eqref{eq:fixedred} the constant coefficient map
$H\to K$ is onto. Thus for every $i$ an element of $H$ has
constant coefficient $\pi_i^{-1}$.
In the algebra generated by any finite subset of $E$, coefficients
in the monomial and group basis can have poles at only finitely many
of the $\pi_i$. Multiplication only introduces extra powers of $q$.
This also completes the proof of Theorem~\ref{thm:main}.

\section{Sharpness of the value two}\label{sec:threshold}

The following result gives a lower bound on $s_r(R)$ in any
counterexample to Problem~7. For a related test using principal
maximal right ideals see Reyes \cite[Theorem~7.9]{Reyes}.

\begin{thm}\label{thm:threshold}
Let $R$ be a Noetherian ring. If all maximal right ideals are
projective, then every essential right ideal has finite colength,
$R$ is right hereditary and $\Kdim R_R\le1$. Consequently
$s_r(R)<\rgd R$ implies $s_r(R)\ge2$.
\end{thm}

\begin{proof}
The hypothesis is equivalent to every simple right module having
projective dimension at most one, by a cyclic presentation.
Hence any maximal submodule of a projective right module is
projective, by dimension shifting.

Fix an essential right ideal $\mathfrak e$, so $\mathfrak e$ meets every nonzero
right ideal nontrivially. For each right ideal $F$ containing
$\mathfrak e$ put
\[
 \mathcal D(F)=\im\bigl(\Hom_R(F,R)\longrightarrow\Hom_R(\mathfrak e,R)\bigr),
\]
where the map is restriction. Evaluation at a finite generating set
of $\mathfrak e$ embeds $\Hom_R(\mathfrak e,R)$ in a finite free left $R$-module.
Thus the $\mathcal D(F)$ are submodules of a Noetherian left module.

We claim that $\mathcal D(F)\subsetneq\mathcal D(G)$ whenever
$\mathfrak e\subseteq G\subsetneq F$ and $G$ is projective. Suppose equality
holds. Take a finite dual basis of $G$, so that
$y=\sum_j b_j\varphi_j(y)$ for $y\in G$, with $b_j\in G$ and
$\varphi_j\in\Hom_R(G,R)$. Choose $\psi_j\in\Hom_R(F,R)$ agreeing
with $\varphi_j$ on $\mathfrak e$. The endomorphism
\[
               u(x)=x-\sum_j b_j\psi_j(x)\qquad (x\in F)
\]
vanishes on $\mathfrak e$ and induces the identity on $F/G$. Since $F$ is
Noetherian, choose $n$ with $\ker u^n=\ker u^{n+1}$. If $u^n(x)\in \mathfrak e$,
then $u^{n+1}(x)=0$, so $u^n(x)=0$. Thus $\im u^n\cap \mathfrak e=0$.
Essentiality forces $u^n=0$, contradicting $F/G\ne0$.

Start with $F=R$. Whenever $F\ne \mathfrak e$, choose a maximal submodule
$G$ of $F$ containing $\mathfrak e$, which exists since $F/\mathfrak e$ is nonzero
and finitely generated. Replace $F$ by $G$. At every step the new
ideal is projective and the restriction image increases strictly.
The ascending chain condition forces the process to end at $\mathfrak e$.
It follows that $\mathfrak e$ is projective and $R/\mathfrak e$ has finite length.

Given a descending sequence $J_n$ of right ideals, choose a right
ideal $C$ maximal among those disjoint from some $J_n$. Such a $C$
exists by right Noetherianity. For all large $n$ we have
$C\cap J_n=0$, and $C\oplus J_n$ is essential. Indeed a nonzero
right ideal disjoint from $C+J_n$ could be added to $C$ while
preserving disjointness from $J_n$. Hence $J_n/J_{n+1}$ embeds
in $R/(C+J_{n+1})$ and has finite length for all large $n$.
This proves $\Kdim R_R\le1$. Applying the same argument to a
constant sequence shows that each right ideal is a summand of a
projective essential right ideal. Thus $R$ is right hereditary.

Finally, if $s_r(R)\le1$, then $\rgd R\le1$. Equality with $s_r(R)$
is immediate when $s_r(R)=1$. Otherwise all simple right modules
are projective. If the socle of $R_R$ were proper, a maximal right
ideal containing it would have a simple direct complement, which
itself would lie in the socle. Hence $R_R$ is semisimple, giving
equality in this case as well.
\end{proof}

\begin{cor}\label{cor:twoideal}
If $R$ is Noetherian with $\rgd R=2$, there is a maximal right
ideal $\mathfrak m$ with $\pd_R\mathfrak m=1$ and
$\pd_R(R/\mathfrak m)=2$.
\end{cor}

\begin{proof}
Some maximal right ideal is nonprojective by
Theorem~\ref{thm:threshold}. Apply dimension shifting.
\end{proof}

\section*{Formal verification and methodology}

\begingroup\small
The GitHub repository
\href{https://github.com/metalica-program/NoetherianRings/tree/f5be320cb9c940ffbc882ecdaaa24b326a080cfb/SimpleDimension}{\texttt{metalica-program/NoetherianRings}}
contains the Lean proofs from \href{https://hexagonmath.org/2701.03853v1}{version~1}.
At commit \texttt{f5be320cb9c9}, the \texttt{SimpleDimension}
directory is a standalone project using Lean~4.36.0 and Mathlib
\href{https://github.com/leanprover-community/mathlib4/commit/fc4f59e577feb1a4956671bc04ac18aaaf8cd842}{\texttt{fc4f59e577fe}}.

In \href{https://github.com/metalica-program/NoetherianRings/blob/f5be320cb9c940ffbc882ecdaaa24b326a080cfb/SimpleDimension/SkewC2/Paper.lean}{\texttt{SkewC2/Paper.lean}},
the namespace \texttt{SkewC2.QT} contains
\texttt{paper} for Theorem~\ref{thm:main},
\texttt{witnesses} for the two right ideals and cyclic quotients
in Corollary~\ref{cor:tp8}, and \texttt{problems\_7\_8} for the existence
of a single domain answering both questions.
In \href{https://github.com/metalica-program/NoetherianRings/blob/f5be320cb9c940ffbc882ecdaaa24b326a080cfb/SimpleDimension/SkewC2/Threshold.lean}{\texttt{SkewC2/Threshold.lean}},
the namespace \texttt{SkewC2.Threshold} contains
\texttt{right} and \texttt{right\_min} for Theorem~\ref{thm:threshold}
and \texttt{right\_witness\_two} for Corollary~\ref{cor:twoideal}.
Right modules are represented by left modules over the opposite
ring. Some formal proofs differ from the arguments here,
particularly for primeness and growth.

The author directed the investigation and has checked and understood
the main statements. OpenAI Codex (GPT-6) was used to develop
the constructions and proofs, compare prior work, write and check
Lean code, and draft and revise the paper. Parallel sessions
contributed to the two-variable construction, the fixed ring
argument and the formalization. Anthropic Claude supplied two
editorial reports on the exposition, arguments and references,
including the application to Problem~8. No independent line-by-line
human verification of all proofs is claimed.

\endgroup

\begin{thebibliography}{99}
\setlength{\itemsep}{2pt plus 1pt minus 1pt}
\setlength{\parsep}{0pt}
\bibitem{Bass}
H. Bass,
\emph{Algebraic K-Theory}, W.~A. Benjamin, New York, 1968.

\bibitem{Bhat}
S.~M. Bhatwadekar,
\href{https://doi.org/10.1112/jlms/s2-13.2.239}{On the global dimension
of some filtered algebras},
\emph{J. London Math. Soc.} (2) \textbf{13} (1976), 239--248.

\bibitem{Fields}
K.~L. Fields,
\href{https://msp.org/pjm/1970/32-2/pjm-v32-n2-p06-s.pdf}{On the global dimension of residue rings},
\emph{Pacific J. Math.} \textbf{32} (1970), 345--349.

\bibitem{Goodearl}
K.~R. Goodearl,
\href{https://doi.org/10.1090/S0002-9947-1975-0382359-7}{Global
dimension of differential operator rings. II},
\emph{Trans. Amer. Math. Soc.} \textbf{209} (1975), 65--85.

\bibitem{GW}
K.~R. Goodearl and R.~B. Warfield, Jr.,
\emph{An Introduction to Noncommutative Noetherian Rings},
2nd ed., London Mathematical Society Student Texts \textbf{61},
Cambridge University Press, Cambridge, 2004.
\href{https://doi.org/10.1017/CBO9780511841699.021}{Appendix,
Some Test Problems for Noetherian Rings}.

\bibitem{Gupta}
A. Gupta,
\href{https://doi.org/10.1017/S1446788712000031}{Modules over quantum
Laurent polynomials},
\emph{J. Aust. Math. Soc.} \textbf{91} (2011), 323--341.

\bibitem{LorenzPre}
M. Lorenz,
\href{https://doi.org/10.1112/jlms/s2-32.1.41}{$K_0$ of skew group
rings and simple Noetherian rings without idempotents},
\emph{J. London Math. Soc.} (2) \textbf{32} (1985), 41--50.
The example numbering refers to
\href{https://archive.mpim-bonn.mpg.de/id/eprint/3436/1/preprint_1984_36.pdf}{MPIM
preprint 1984-36}, Example~1.8.

\bibitem{MO}
Mare,
\href{https://mathoverflow.net/questions/289562}{Global dimension
of noetherian rings}, MathOverflow, question 289562, 30 December
2017.

\bibitem{MP}
J.~C. McConnell and J.~J. Pettit,
\href{https://doi.org/10.1112/jlms/s2-38.1.47}{Crossed products and
multiplicative analogues of Weyl algebras},
\emph{J. London Math. Soc.} (2) \textbf{38} (1988), 47--55.

\bibitem{Rainwater}
J. Rainwater,
\href{https://doi.org/10.1080/00927878708823527}{Global dimension
of fully bounded Noetherian rings},
\emph{Comm. Algebra} \textbf{15} (1987), 2143--2156.

\bibitem{Reyes}
M.~L. Reyes,
\href{https://doi.org/10.1007/s10468-011-9273-7}{Noncommutative
generalizations of theorems of Cohen and Kaplansky},
\emph{Algebr. Represent. Theory} \textbf{15} (2012), 933--975.

\bibitem{Stafford}
J.~T. Stafford,
\href{https://doi.org/10.1017/S0305004100059089}{Homological
properties of the enveloping algebra $U(\mathfrak{sl}_2)$},
\emph{Math. Proc. Cambridge Philos. Soc.} \textbf{91} (1982), 29--37.

\bibitem{Teply}
M.~L. Teply,
\href{https://doi.org/10.1017/S0004972700002689}{Global dimensions
of right coherent rings with left Krull dimension},
\emph{Bull. Austral. Math. Soc.} \textbf{39} (1989), 215--223.

\bibitem{Warfield}
R.~B. Warfield, Jr.,
Noncommutative localized rings,
in \emph{S\'eminaire d'Alg\`ebre P. Dubreil et M.-P. Malliavin},
Lecture Notes in Math. \textbf{1220}, Springer, Berlin, 1986, 178--200.

\bibitem{ZN}
A.~E. Zalesskii and O.~M. Neroslavskii,
There exist simple Noetherian rings with zero divisors but without
idempotents, \emph{Comm. Algebra} \textbf{5} (1977), 231--244
(in Russian).
\end{thebibliography}
\end{document}